\documentclass[10pt,a4paper]{amsart}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+lm.map}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=54pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Adelic comparison for a placed weighted W tensor},pdfauthor={Lucas Duchet-Annez}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}

\newcommand{\E}{\mathbf E}
\newcommand{\ket}[1]{\lvert #1\rangle}
\title{Adelic comparison for a placed weighted \texorpdfstring{\(W\)}{W} tensor}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 15A69; Secondary 11G50.}
\keywords{Placed tensors, adelic comparison, integral restrictions, moment convergence}
\begin{document}
\begin{abstract}
We study local tensor functionals on a weighted \(W\) tensor whose
three indices are placed at specified points. Two projections and
a contraction give distance-dependent lower bounds; a product of
two matrices gives an upper bound. These bounds agree on a straight
path with equal adjacent lengths. For unequal adjacent lengths the
longer edge determines the exact critical logarithmic coefficient.
For an equilateral placement, a uniform small-scale estimate
characterizes moment compactness for weighted families indexed by primes.
The estimates apply to every simultaneous comparison law in the
sense of OpenAI's adelic tensor comparison theorem.
\end{abstract}
\maketitle
\tableofcontents

\section{Setup}

Fix a placement \(x=(x_1,x_2,x_3)\) of the three tensor
indices in the Euclidean plane. Let
\[
 a=|x_1-x_2|,\qquad b=|x_2-x_3|,\qquad d=|x_1-x_3|,
 \qquad a,b>0.
\]
We use the tensor functional \(H\) and local random functionals
\(P_\lambda\) of \cite[Definition~1.2 and Theorem~1.3]{SA}, with
their convention of natural logarithms. We use only additivity
under tensor products, monotonicity under integral linear maps,
the direct sum rule, and the adelic inequality. For an integral
tensor \(T\ne0\) the last says
\begin{equation}\label{adelic}
 0\le H(T)-P_\lambda(T),\qquad
 \sum_p\E_p\bigl[H(T)-P_\lambda(T)\bigr]
   \le \lambda\,h_\infty(T).
\end{equation}
The first inequality holds on the support of the local law. For
the same realization used at every scale the loss is nonnegative,
nondecreasing and concave in \(\lambda\)
\cite[Corollary~2.2]{SA}. For a rational integral tensor,
\(h_\infty(T)=\log\|T\|_{\mathrm F}\), the logarithm of its Frobenius
norm in the given bases. These facts are inputs, not new adelic
comparison theorems.

For a positive integer \(q\) put
\[
 T(q)=\ket{000}+q\bigl(\ket{110}+\ket{011}\bigr).
\]
Here \(\ket{ijk}=e_i\otimes e_j\otimes e_k\). Swapping the two
basis vectors in the middle factor turns this into a weighted
\(W\) tensor. The unweighted tensor and its equivalence class are
classical \cite{DVC}. Over the trivial valuation a nonzero
rescaling on the middle factor gives
\(H(T(q))=H(T(1))\) for the same placement. The point here is to
retain both the integral weights and all three distances in the
local comparison.

\section{Distance bounds and an exact case}

At a prime \(p\) let \(q=p^m\) with \(m\ge1\). For \(\ell>0\) and
\(r\ge0\), write
\[
 W_{\lambda,p}(\ell,r)=\ell\log(1+p^{-\lambda r/\ell}),
 \qquad W_{\lambda,p}(0,r)=0 .
\]
This is the value of the two-index matrix
\(\operatorname{diag}(1,p^r)\) at distance \(\ell\) when \(r\)
is an integer. It follows directly from the two-term direct sum
rule. At distance zero, combining the two indices gives a
primitive vector at one point of value zero. The geometric
two-index value for rank two is \(\ell\log2\).

\begin{thm}\label{bounds}
For every supported local realization and every \(\lambda>0\),
\begin{multline}
 \max\{W_{\lambda,p}(a,m),W_{\lambda,p}(b,m),
                 W_{\lambda,p}(d,2m)\}\\
 \le P_\lambda(T(p^m);x)
 \le W_{\lambda,p}(a,m)+W_{\lambda,p}(b,m).
\end{multline}
If \(a=b=w\) and \(d=2w\), then
\[
 P_\lambda(T(p^m);x)=2w\log(1+p^{-\lambda m/w}),
 \qquad H(T(p^m);x)=2w\log2 .
\]
\end{thm}

\begin{proof}
Project either outer index onto its zero coordinate. The two
resulting matrices have Smith factors \(1,p^m\) and live on the
two adjacent edges. Contracting the middle index by the row
\((1,1)\) gives the matrix
\(\left(\begin{smallmatrix}1&p^m\\p^m&0\end{smallmatrix}\right)\)
on the opposite edge. Its determinant is \(-p^{2m}\) and one
entry is a unit, so its Smith factors are \(1,p^{2m}\).
Unimodular changes of coordinates are integral in both
directions. These three restrictions give the lower bound.

For the upper bound put the matrix
\(\operatorname{diag}(1,p^m)\) on each adjacent edge, take their
tensor product, and group the two indices at \(x_2\). At that
point apply the integral map sending \(e_{00}\) to \(e_0\),
\(e_{10},e_{01}\) to \(e_1\) and \(e_{11}\) to zero. The
result is exactly \(T(p^m)\). Additivity and restriction give
the upper bound. For \(a=b=w,\ d=2w\), the opposite-edge
bound equals this upper bound. The same restrictions at the
trivial valuation prove the stated value of \(H\).
\end{proof}

\begin{cor}\label{critical}
For each active prime \(p\), choose an integer \(m_p\ge1\) and
set \(L=\max(a,b)\). The sum of the expected local values over
active primes converges exactly when
\[
 \sum_{p\ \mathrm{active}}p^{-\lambda m_p/L}<\infty .
\]
In particular, for all primes active and \(m_p=4\), the
threshold is \(4\lambda>L\). If \(a\ne b\), at the threshold
\(4\lambda=L\) there is a constant \(C\) such that
\[
 \sum_{p\le X}\E_p P_\lambda(T(p^4);x)
     = L\log\log X+C+o(1).
\]
No choice of the supported local laws enters the coefficient \(L\).
\end{cor}

\begin{proof}
The longest-wire lower bound and the sum of the two wire
upper bounds are comparable to \(p^{-\lambda m_p/L}\),
uniformly in \(p,m_p\), since \(\log(1+t)\) is comparable to
\(t\) on \(0\le t\le1\). For the one-step family, convergence
above the threshold follows by comparison with the integer
sum; divergence at and below it follows from the divergence
of \(\sum_p1/p\). At equality and for \(a\ne b\), the difference
between the expected value and the longest wire is between
zero and \(S p^{-L/S}\), where \(S=\min(a,b)<L\).
That error is summable. The longest wire equals
\(L/p+O(L/p^2)\); Mertens's prime reciprocal theorem
\cite{Mertens} gives the claimed constant and coefficient.
\end{proof}

The equilateral case at its critical scale is not covered by
the last assertion. In that case the bounds need not yield an
exact logarithmic coefficient.

\section{Uniform small-scale loss}

Now let \(a=b=d=w>0\). For each active prime choose
\(k_p\ge1\) and set \(m_p=4k_p\), \(E_p=k_p\log p\).
For \(s>0\) define the normalized expected loss
\[
 G_p(s)=w^{-1}\E_p\bigl[H(T(p^{4k_p});x)
                 -P_{ws/4}(T(p^{4k_p});x)\bigr].
\]
The following bound is on the expected loss, not on all local
realizations at small scale.

\begin{thm}\label{small}
Put \(c=\log2-2\log(1+e^{-2})>0\). Uniformly in the prime,
multiplicity and simultaneous comparison law,
\[
 \frac c2\min(sE_p,1)\le G_p(s)\le2\min(sE_p,1)
 \qquad (s>0).
\]
\end{thm}
\begin{proof}
The restriction to one wire gives \(H/w\ge\log2\).
At \(s=2/E_p\), the two-wire upper bound gives
\(P_{ws/4}/w\le2\log(1+e^{-2})\), so \(G_p\ge c\) there.
Nonnegative increasing concavity from
\cite[Corollary~2.2]{SA} gives
\(G_p(s)\ge c\min(sE_p/2,1)\).
For the upper bound at small scale, apply \eqref{adelic}
to the single array \(T(p^{4k_p})\). The other prime losses
are nonnegative. It follows that
\[
 G_p(s)\le\frac{s}{8}\log(1+2e^{8E_p})
 \le s\bigl(E_p+\tfrac18\log3\bigr)\le2sE_p.
\]
On the other hand \(P_{ws/4}\ge0\) by restriction to the unit
entry, and the geometric two-wire bound gives \(H/w\le2\log2<2\).
\end{proof}

Here is an application where the uniformity matters. Allow
nonnegative weights \(\alpha_p\) with bounded total mass, varying
over a collection of families. The weighted distribution of
\(E_p\) is the finite measure \(\mu=\sum_p\alpha_p\delta_{E_p}\).
All such measures are supported on the locally finite set
\(\{k\log p:k\ge1,\ p\text{ prime}\}\). We do not assign a canonical
measure to the primes.

\begin{cor}\label{mom}
Fix \(r>0\) and \(\beta>r\). For \(\delta>0\) let
\[
 J_\delta=\int_0^\delta\sum_p\alpha_p
                   G_p(s)^\beta\,\frac{ds}{s^{r+1}}.
\]
Then \(J_\infty\) is comparable to \(\int E^r\,d\mu\) with
constants depending only on \(r,\beta\). The following conditions
on a collection of these families are equivalent:
\begin{enumerate}
\item \(J_\delta\) tends to zero uniformly as \(\delta\downarrow0\).
\item \(\int_{E>R}E^r\,d\mu\) tends to zero uniformly as \(R\to\infty\).
\item The measures are relatively compact for weak convergence
together with convergence of their \(r\)-th moments.
\end{enumerate}
\end{cor}

\begin{proof}
By Theorem~\ref{small} and Tonelli, \(J_\delta\) is
comparable to the integral over the atoms of
\[
 E^r\int_0^{\delta E}\min(t,1)^\beta\,\frac{dt}{t^{r+1}} .
\]
The inner integral at infinity is finite and positive because
\(\beta>r>0\). If \(E>1/\delta\), it is bounded below by
its value at \(1\), proving one direction of the uniform tail
criterion. Conversely, split at \(E=R\). Above \(R\), use the
full integral bound. Below \(R\), the contribution is bounded
by a constant times \(\delta^{\beta-r}R^\beta\mu([0,\infty))\).
Sending \(R\) to infinity first in the tail bound and then
\(\delta\) to zero proves the converse.

For compactness, bounded masses give a subsequence converging
at each atom by diagonal selection. Uniform \(r\)-tails control
both tails of mass and tails of \(r\)-moments, hence yield the
convergence in (3). Conversely, a sequence violating uniform
tails could not have a subsequence converging weakly with its
moments: along such a subsequence subtract the integrals of a
bounded continuous cutoff of \(E^r\) from the converging total
moments and then remove the cutoff.
\end{proof}

The power in this criterion is taken after local expectation
and before summing over primes. The compactness argument is a
general uniform-integrability argument; the specific assertion
here is the two-sided control by the placed-tensor losses.
Throughout, at a summand for \(p\) the coefficient tensor is
allowed to vary with \(p\). We apply the adelic inequality to each
array separately. We do not assume there is one adelic tensor
with all these local forms, and the result does not give a
geometric realization of the placements.

\subsection*{Methodology}
AI assistance was used to organize this manuscript, check proof
exposition, and screen references. The proofs do not depend on
computer calculations. This assistance is not independent
mathematical review.

\end{document}